\pdfoutput=1
\documentclass[11pt]{article}
\usepackage[margin=1in]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,microtype}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{xcolor}
\usepackage{tikz}
\usepackage[colorlinks=true,linkcolor=blue!50!black,citecolor=blue!50!black,urlcolor=blue!50!black,bookmarksnumbered=true]{hyperref}
\usepackage{bookmark}
\hypersetup{pdftitle={The critical density in one-dimensional inverse-square percolation},pdfauthor={Yan Ru Pei},pdfkeywords={long-range percolation, inverse-square interaction, discontinuous phase transition, critical density, Imbrie-Newman conjecture}}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\numberwithin{equation}{section}
\newcommand{\Z}{\mathbb Z}
\newcommand{\R}{\mathbb R}
\newcommand{\Pp}{\mathbb P}
\newcommand{\E}{\mathbb E}
\newcommand{\1}{\mathbf 1}
\newcommand{\cl}{\mathcal C}
\newcommand{\TV}{\operatorname{TV}}
\newcommand{\dd}{\mathrm d}
\makeatletter\g@addto@macro\bfseries{\boldmath}\makeatother

\title{The critical density in one-dimensional\\inverse-square percolation}
\author{Yan Ru Pei\\[2pt]\small\href{mailto:yanrpei@gmail.com}{\texttt{yanrpei@gmail.com}}}
\date{December 22, 2026\\[3pt]\small\url{https://doi.org/10.5281/zenodo.25536532}}
\begin{document}
\maketitle

\begin{abstract}
In independent percolation on \(\Z\), join \(x\) and \(y\) with probability \(1-e^{-\lambda J_{|x-y|}}\), where \(n^2J_n\to B\in(0,\infty)\). The density \(\theta\) of the infinite cluster is known to jump at the critical value \(\lambda_c\), with \(\lambda_cB\,\theta(\lambda_c)^2\ge1\). Imbrie and Newman conjectured in 1988 that equality holds. We prove this, following the strategy of Bhattacharya's recent proof for Ising chains. In place of the pressure of the spin system we use the mean excess per vertex, that is edges minus vertices plus components. Its derivative in the coupling at distance \(d\) is the probability that \(0\) and \(d\) are connected. Removing long-range coupling of small total mass \(\ell\) lowers it by at least \(\theta^2\ell\) to first order, even if the removal destroys the infinite cluster. We compare this with the logarithmic boundary cost of finite blocks. On suitable scales a block then splits into finitely many intervals, each filled by a single cluster at density \(\theta\). If \(\lambda B\theta^2>1\), the endpoints between such intervals are too costly to occur, and percolation survives at a slightly smaller \(\lambda\).
\end{abstract}

\section{Introduction}\label{sec:intro}

Let \(J_1,J_2,\dots\ge0\) satisfy \(\sum_nJ_n<\infty\) and
\begin{equation}\label{eq:B}
 n^2J_n\longrightarrow B\in(0,\infty).
\end{equation}
No other assumption is made, and finitely many \(J_n\) may vanish. For \(\lambda\ge0\) open each pair \(\{x,y\}\subset\Z\) independently with probability \(1-\exp(-\lambda J_{|x-y|})\). Let
\[
 \theta(\lambda)=\Pp_\lambda(0\leftrightarrow\infty),\qquad \lambda_c=\inf\{\lambda:\theta(\lambda)>0\}.
\]
Here \(0\leftrightarrow\infty\) means that the cluster of \(0\) is infinite. One has \(0<\lambda_c<\infty\) (Remark~\ref{rem:finite}).

Inverse-square decay is the borderline case in one dimension, and there the transition is discontinuous. Newman and Schulman \cite{NS} proved that percolation occurs, and Aizenman and Newman \cite{AN} that \(\theta\) jumps at \(\lambda_c\). The jump comes from the dichotomy \cite{AN,NS}
\begin{equation}\label{eq:lower}
 \theta(\lambda)=0\quad\text{or}\quad \lambda B\,\theta(\lambda)^2\ge1,
\end{equation}
so that \(\lambda_cB\,\theta(\lambda_c)^2\ge1\). Imbrie and Newman \cite{IN} conjectured that this is an equality. Bäumler and Hutchcroft \cite[p.~2]{BH} recall the conjecture in the generality of \eqref{eq:B} and describe it as open.

\begin{theorem}\label{thm:main}
Under \eqref{eq:B}, \(\lambda_cB\,\theta(\lambda_c)^2=1\).
\end{theorem}

The short-range couplings move \(\lambda_c\), but the density at the threshold depends on them only through the product \(\lambda_cB\). The lower bound is \eqref{eq:lower}. We prove the upper bound, for which we have found no earlier proof.

\begin{proposition}\label{prop:upper}
Under \eqref{eq:B}, \(\lambda_cB\,\theta(\lambda_c)^2\le1\).
\end{proposition}

Two recent papers proved the corresponding statement for related models. Bäumler and Hutchcroft \cite{BH} did so for percolation on the hierarchical lattice, with a kernel for which the transition is discontinuous. Bhattacharya \cite{Bh} did so for inverse-square Ising chains. We follow the outline common to both. Suppose \(\lambda_cB\,\theta(\lambda_c)^2>1\). If a typical long block at \(\lambda_c\) contains one cluster of density close to \(\theta(\lambda_c)\), then this holds at one fixed length with high probability, and by continuity also slightly below \(\lambda_c\). A renormalization argument, which goes back to \cite{NS,IN} and which we use in the form of Duminil-Copin, Garban and Tassion \cite{DGT}, then produces an infinite cluster below \(\lambda_c\).

The difficulty is the assumption on blocks. The infinite cluster has density \(\theta\) in a long block, but inside the block it could fall into many pieces that are joined only outside. The hierarchical proof excludes this by a comparison with a multipartite random graph, which relies on all points of two different blocks seeing the same coupling. For Ising chains Bhattacharya argues through the pressure, whose response to a small change in the couplings he controls with the Lee--Yang theorem. We carry out his argument for percolation, with substitutes for the pressure and for the Lee--Yang theorem.

\paragraph{The proof.} There are four steps.
\begin{enumerate}
\item We replace the pressure by the mean excess per vertex \(p\) of the graph, defined in Section~\ref{sec:excess}. Its derivative in the coupling \(\lambda J_d\) is \(\Pp(0\leftrightarrow d)\). Up to an affine function of the couplings, \(p\) is the mean number of clusters per vertex, which serves as a free energy for percolation in the work of Durrett and Nguyen \cite{DN} and of Aizenman, Kesten and Newman \cite{AKN}. The amount \(c(N)\) by which a block of length \(N\) falls short of \(Np\) is nondecreasing in \(N\) and at most \(\lambda B\log N\) to leading order.
\item If couplings of total mass \(\ell\to0\) are removed, then \(p\) decreases by at least \(\theta^2\ell-o(\ell)\), where \(\theta\) is the density \emph{before} the removal (Lemma~\ref{lem:response}). At \(\lambda_c\) every such removal may destroy the infinite cluster, so monotonicity alone gives nothing. As in \cite{Bh}, we compare the removed edges with a ghost field of strength \(2\ell\), which restores the density. One then has to control weaker fields too, and here Bhattacharya uses the Lee--Yang theorem. For percolation the effect of the field is given by the Laplace transform of the cluster size. Two of its values have the same limit, and this forces the cluster to be much smaller or much larger than \(1/\ell\).
\item Steps 1 and 2 bound from below the number of connected pairs inside a block. On suitable scales the bound is saturated, and the internal clusters of the block fill finitely many intervals, one cluster in each, at density exactly \(\theta\) (Proposition~\ref{prop:structure}).
\item An endpoint between two such intervals near a given position needs a long stretch of closed edges between two sets of density \(\theta\). At resolution \(1/V\) this costs \(V^{-\lambda B\theta^2}\), while there are only \(V\) positions. If \(\lambda B\theta^2>1\) there is no endpoint, and one cluster fills the block (Proposition~\ref{prop:interface}).
\end{enumerate}
Much of this follows Bhattacharya's treatment of the Ising chain, with clusters in place of spin profiles. We take from it the deficit and its monotonicity, the comparison with a field of strength \(2\ell\), the selected scales, the energy comparison, the smoothing and total variation argument in step 3, the count of cuts near an interface in step 4, and the facing layers used in Section~\ref{sec:conclusion}. New here are the excess in place of the pressure, the argument with the Laplace transform in place of the Lee--Yang theorem, the description of a block by one cluster in each interval, and the use of independence across a cut in place of his Gaussian estimate. A gap in the cluster sizes similar to that in step 2 appears in \cite[proof of Lemma~3.1]{BH}, for the couplings that leave a hierarchical block.

Sections~\ref{sec:excess}--\ref{sec:interface} carry out these steps and Section~\ref{sec:conclusion} proves the theorem. Section~\ref{sec:remarks} records what the proof uses. Appendix~\ref{app:lower} proves \eqref{eq:lower} for general kernels, following \cite{DGT}, and Appendix~\ref{app:site} proves the renormalization criterion.

\paragraph{Conventions.} A \emph{kernel} is a sequence \(K=(K_d)_{d\ge1}\) with \(K_d\ge0\) and \(\sum_dK_d<\infty\). Let \(G_K\) be the random multigraph on \(\Z\) in which the pairs \(\{x,y\}\) carry independent Poisson numbers of edges with means \(K_{|x-y|}\). Its clusters are those of percolation with probabilities \(1-\exp(-K_{|x-y|})\). Write \(\Pp_K\) for its law, \(\cl_0\) for the cluster of \(0\) and \(\theta_K=\Pp_K(|\cl_0|=\infty)\). For a finite interval \(I\) of integers, \(\Pp_K^I\) refers to the graph induced on \(I\), and an \emph{internal cluster} of \(I\) is a cluster of that graph. For kernels \(H\) and \(D\) we realize \(G_{H+D}\) as the union of independent copies of \(G_H\) and \(G_D\). All comparisons between kernels use this coupling. We refer to the Harris--FKG inequality for increasing functions of independent variables as Harris' inequality.

\section{The mean excess per vertex}\label{sec:excess}

For a finite multigraph let
\[
 Q=\#\text{edges}-\#\text{vertices}+\#\text{components}\ge0
\]
be its excess, or cyclomatic number. For the graphs below the mean excess per vertex is \(\sum_dK_d-1\) plus the mean number of clusters per vertex. Parts (a) and (b) of the next lemma correspond to \cite[Lemma~S3.1]{Bh}. Adding an edge raises \(Q\) by \(1\) if its endpoints are already connected and leaves \(Q\) unchanged otherwise. Let \(q_K(N)\) be the expectation of \(Q\) for \(G_K\) induced on \([1,N]\), with \(q_K(0)=0\).

\begin{lemma}\label{lem:excess}
Let \(K\) be a kernel.
\begin{enumerate}
\item[(a)] The increments \(a_N=q_K(N+1)-q_K(N)\) are nondecreasing in \(N\) and at most \(\sum_dK_d\). With \(p_K=\lim_Na_N\) one also has \(q_K(N)/N\to p_K\).
\item[(b)] The deficit \(c_K(N)=Np_K-q_K(N)\) is nonnegative, nondecreasing in \(N\) and at most \(\sum_d\min(d,N)K_d\).
\item[(c)] Let \(H\le K\), \(D=K-H\) and \(K^u=H+uD\) for \(0\le u\le1\). Then
\begin{align*}
 q_K(N)-q_H(N)&=\int_0^1\sum_{1\le i<l\le N}D_{l-i}\,\Pp^{[1,N]}_{K^u}(i\leftrightarrow l)\,\dd u,\\
 p_K-p_H&=\int_0^1\sum_dD_d\,\Pp_{K^u}(0\leftrightarrow d)\,\dd u.
\end{align*}
\end{enumerate}
\end{lemma}

\begin{proof}
(a) Attach the vertex \(0\) to the graph on \([1,N]\). The excess increases by \(\sum_C(e(0,C)-1)_+\), where the sum is over the internal clusters \(C\) of \([1,N]\) and \(e(0,C)\) is the number of edges between \(0\) and \(C\). Passing from \([1,N]\) to \([1,N+1]\) enlarges and merges clusters and adds edges at \(0\). Since \((a+b-1)_+\ge(a-1)_++(b-1)_+\) for integers \(a,b\ge0\), the sum does not decrease. It is at most the number of edges from \(0\) to \([1,N]\), whose mean is at most \(\sum_dK_d\). The last claim follows by averaging the increments.

(b) We have \(c_K(N+1)-c_K(N)=p_K-a_N\ge0\) and \(c_K(0)=0\). For the upper bound cut \([1,MN]\) into \(M\) blocks of length \(N\). At most \(M\min(d,N)\) pairs at distance \(d\) lie in different blocks, and each edge between different blocks raises \(Q\) by at most \(1\). So \(q_K(MN)\le Mq_K(N)+M\sum_d\min(d,N)K_d\). Divide by \(M\) and let \(M\to\infty\).

(c) If a pair \(e\) carries a Poisson number of edges with mean \(\mu\), then \(\frac{\dd}{\dd\mu}\E f(G)=\E[f(G+e)-f(G)]\). For \(f=Q\) the right side is the probability that the endpoints of \(e\) are connected. Integrating along \(K^u\) gives the first formula. For the second, divide by \(N\). As \(i\) and \(N-i\) tend to infinity, \(\Pp^{[1,N]}_{K^u}(i\leftrightarrow i+d)\to\Pp_{K^u}(0\leftrightarrow d)\), and \(\sum_dD_d<\infty\) allows passage to the limit.
\end{proof}

If \(d^2K_d\to\beta\), part (b) gives
\begin{equation}\label{eq:log}
 0\le c_K(N)\le\beta\log N+o(\log N).
\end{equation}

\paragraph{A ghost field.} Add a vertex \(g\) and join it to each \(x\in\Z\) by an independent Poisson number of edges with mean \(h\ge0\). Write \(\Pp_{K,h}\) for the law of the extended graph, in which connections may pass through \(g\). Then
\[
 M_K(h):=\Pp_{K,h}(0\leftrightarrow g)=1-\E_Ke^{-h|\cl_0|},
\]
where \(e^{-h\cdot\infty}=0\) for \(h>0\). As in Lemma~\ref{lem:excess}(c), the mean of \(Q\) on \([1,N]\cup\{g\}\), divided by \(N\), converges to
\begin{equation}\label{eq:field}
 p_K(h)=p_K+\int_0^hM_K(t)\,\dd t .
\end{equation}
Moreover, for \(H\le K\), \(D=K-H\) and \(\ell=\sum_dD_d\),
\begin{equation}\label{eq:fieldresponse}
 p_K(h)-p_H(h)=\int_0^1\sum_dD_d\,\Pp_{K^u,h}(0\leftrightarrow d)\,\dd u\ \ge\ \ell\,M_H(h)^2 .
\end{equation}
Indeed, by Harris' inequality and monotonicity,
\[
\Pp_{K^u,h}(0\leftrightarrow d)\ge\Pp_{K^u,h}(0\leftrightarrow g,\ d\leftrightarrow g)\ge M_{K^u}(h)^2\ge M_H(h)^2.
\]

\section{Removing a small amount of coupling}\label{sec:response}

\begin{lemma}\label{lem:response}
Let \(K\) be a kernel and \(\theta=\theta_K\). For \(r>0\) let \(0\le D_r\le K\) be kernels with \(\ell_r=\sum_dD_r(d)>0\) and \(\ell_r\to0\) as \(r\to0\), and put \(H_r=K-D_r\). Then
\[
 p_K-p_{H_r}\ge\theta^2\ell_r-o(\ell_r).
\]
\end{lemma}

Letting \(h\to0\) in \eqref{eq:fieldresponse} shows that the left side is at least \(\theta_{H_r}^2\ell_r\). This is useless if \(\theta_{H_r}=0\), as may happen for every \(r>0\) when \(K\) is critical. We use \eqref{eq:fieldresponse} at \(h=2\ell_r\) instead. A field of this strength restores the density of \(K\), as Bhattacharya observed for the Ising chain \cite[proof of Theorem~S2.2]{Bh}.

\begin{proof}
Let \(X_r=2\ell_r|\cl_0|\) under \(\Pp_{H_r}\), a random variable with values in \((0,\infty]\). We claim that
\begin{equation}\label{eq:laplace}
 \E e^{-tX_r}\longrightarrow1-\theta\qquad\text{for every fixed }t>0 .
\end{equation}

For the upper bound at \(t=1\) use \(G_K=G_{H_r}\cup G_{D_r}\). Let \(A\) be the cluster of \(0\) in \(G_{H_r}\). If \(A\) is finite and no edge of \(G_{D_r}\) touches \(A\), then \(A\) is also the cluster of \(0\) in \(G_K\). Given \(A\), the number of edges of \(G_{D_r}\) touching \(A\) is Poisson with mean at most \(2\ell_r|A|\), because \(G_{D_r}\) is independent of \(G_{H_r}\). Hence
\[
 1-\theta\ \ge\ \E e^{-X_r}\ \ge\ \E e^{-2X_r}.
\]
For the lower bound, the cluster of \(0\) is smaller in \(G_{H_r}\) than in \(G_K\). So for every \(t>0\)
\[
 \E e^{-tX_r}\ \ge\ \E_Ke^{-2\ell_rt|\cl_0|}\ \longrightarrow\ \Pp_K(|\cl_0|<\infty)=1-\theta .
\]
This proves \eqref{eq:laplace} for \(t=1\) and \(t=2\). Subtracting, \(\E[e^{-X_r}(1-e^{-X_r})]\to0\), so \(\Pp(\varepsilon<X_r<1/\varepsilon)\to0\) for every \(\varepsilon\in(0,1)\). With the case \(t=1\) this gives \(\Pp(X_r\le\varepsilon)\to1-\theta\) for every \(\varepsilon\in(0,1)\), and \eqref{eq:laplace} follows for all \(t>0\).

In terms of the field, \(M_{H_r}(2\ell_rt)\to\theta\) for every \(t>0\). Also \(M_K(2\ell_rt)\to\theta\). By \eqref{eq:field} and \eqref{eq:fieldresponse} at \(h=2\ell_r\),
\begin{align*}
 p_K-p_{H_r}&=p_K(2\ell_r)-p_{H_r}(2\ell_r)-\int_0^{2\ell_r}(M_K-M_{H_r})(h)\,\dd h\\
 &\ge\ell_rM_{H_r}(2\ell_r)^2-2\ell_r\int_0^1(M_K-M_{H_r})(2\ell_rt)\,\dd t .
\end{align*}
The first term is \(\theta^2\ell_r-o(\ell_r)\). The last integral tends to \(0\) by bounded convergence.
\end{proof}

\section{Clusters inside selected blocks}\label{sec:structure}

Fix \(\lambda\) with \(\theta=\theta(\lambda)>0\). Write \(K=\lambda J\) and \(\beta=\lambda B\), so that \(d^2K_d\to\beta\), and fix \(c_0>\beta\). By \eqref{eq:log}, \(c_K(2^k)-c_0k\log2\to-\infty\) as \(k\to\infty\). Let \(k_1<k_2<\cdots\) be the indices \(k\ge0\) at which this sequence is strictly smaller than all its earlier values, and put \(N_s=2^{k_s}\). Then
\begin{equation}\label{eq:record}
 c_K(N_s)-c_K(2^{-j}N_s)\le c_0\,j\log2\qquad(0\le j\le k_s).
\end{equation}
The scales \(N_s\) depend on \(K\) and \(c_0\) only. This choice of scales and the energy comparison below are those of \cite[Lemma~S3.1 and Proposition~S3.2]{Bh}.

\paragraph{Cluster profiles.} Let \(x\in(0,1]\), and let \(I_s\) be intervals of integers with \(|I_s|\le N_s\) and \(|I_s|/N_s\to x\). Translate \(I_s\) to \([1,|I_s|]\) and divide by \(N_s\), so that it becomes a subset of \([0,1]\). List the internal clusters \(C_1,C_2,\dots\) of \(I_s\) in order of decreasing size, with ties broken by a fixed rule, and let
\[
 \nu^s_k=\frac1{N_s}\sum_{i\in C_k}\delta_{i/N_s}.
\]
The \(k\)-th measure has mass at most \(1/k\). So the sequences \((\nu^s_k)_{k\ge1}\) take values in a compact metrizable space, with weak convergence in each coordinate, and every subsequence has a further subsequence that converges in law. The limits live on \([0,x]\).

\begin{lemma}\label{lem:ceiling}
Every subsequential limit in law has the form \(\nu_k=\theta z_k\,\dd y\) with \(z_k\ge0\) and \(\sum_kz_k\le1\) almost everywhere on \([0,x]\), almost surely.
\end{lemma}

\begin{proof}
Fix \(\eta>0\) and \(M<\infty\). For large \(s\) an internal cluster with at least \(\eta N_s\) points has at least \(M\) points. So the number of points of an interval that lie in such clusters is at most the number of its points whose cluster in \(\Z\) has size at least \(M\). By the ergodic theorem the proportion of the latter in an interval whose length tends to infinity converges in probability to \(\Pp_K(|\cl_0|\ge M)\). At most \(1/\eta\) clusters are involved. Passing to the limit on open intervals with rational endpoints, and then letting \(M\to\infty\) and \(\eta\to0\), we get \(\sum_k\nu_k(A)\le\theta|A|\) for all intervals \(A\subset[0,x]\), almost surely.
\end{proof}

\begin{proposition}\label{prop:structure}
Every subsequential limit in law has, almost surely, \(z_k=\1_{S_k}\), where the \(S_k\) form a partition of \([0,x]\) up to null sets, only finitely many \(S_k\) are nonnull, and each \(S_k\) is a finite union of intervals.
\end{proposition}

\begin{proof}
The kernels \(L_r\), the smoothing operators \(P_v\) and the total variation argument below are those of \cite[Lemma~S3.4 and (S3.13)--(S3.26)]{Bh}, applied to all clusters at once.\par\smallskip\noindent\emph{The removed couplings.} Fix \(0<b<\beta\). For \(r>0\) let
\[
 L_r(d)=b\int_0^rve^{-vd}\,\dd v\le\min\Bigl(\frac b{d^2},\frac{br^2}2\Bigr),\qquad D_r=\min(K,L_r),\quad H_r=K-D_r .
\]
There is \(R_0\) with \(K_d\ge b/d^2\) for \(d>R_0\). So \(D_r\) and \(L_r\) differ only at \(d\le R_0\), and
\[
 \ell_r=\sum_dL_r(d)+O(r^2)=b\int_0^r\frac v{e^v-1}\,\dd v+O(r^2)=br+O(r^2).
\]
By Lemma~\ref{lem:response}, \(\Delta_r:=p_K-p_{H_r}\ge\theta^2br-o(r)\) as \(r\to0\).

\emph{Energy comparison.} Let \(F(n)=q_K(n)-q_{H_r}(n)=n\Delta_r-c_K(n)+c_{H_r}(n)\ge0\). Take \(n=|I_s|\) and \(m=2^{-j}N_s\) with \(m\le n\). Since \(F(m)\ge0\) and since \(c_K\) and \(c_{H_r}\) are nondecreasing, \eqref{eq:record} gives
\[
 F(n)\ge F(n)-F(m)\ge(n-m)\Delta_r-\bigl[c_K(N_s)-c_K(m)\bigr]\ge(n-m)\Delta_r-c_0j\log2 .
\]
On the other hand Lemma~\ref{lem:excess}(c), monotonicity in the kernel and \(D_r\le L_r\) bound \(F(n)\) from above. Together,
\begin{equation}\label{eq:energy}
 \bigl(|I_s|-2^{-j}N_s\bigr)\Delta_r-c_0j\log2\ \le\sum_{\substack{i<l\\ i,l\in I_s}}L_r(l-i)\,\Pp_K^{I_s}(i\leftrightarrow l).
\end{equation}

\emph{Passage to the limit.} Take \(r=V/N_s\) with \(V\) fixed. Since \(L_{V/N}(d)=bN^{-2}\int_0^Vve^{-vd/N}\,\dd v\), the right side of \eqref{eq:energy} equals
\[
 \E\sum_k\frac b2\int_0^Vv\left[\iint e^{-v|y-w|}\,\nu^s_k(\dd y)\,\nu^s_k(\dd w)-\frac{|C_k|}{N_s^2}\right]\dd v .
\]
The subtracted terms add up to at most \(bV^2/(4N_s)\). For every \(k_0\) the terms with \(k>k_0\) contribute at most a constant depending on \(b\) and \(V\) times \(\sum_{k>k_0}k^{-2}\le1/k_0\), and each term is weakly continuous. For \(v>0\) let
\[
 (P_vf)(y)=\frac v2\int_\R e^{-v|y-w|}f(w)\,\dd w,
\]
and extend \(z_k\) by \(0\) outside \([0,x]\). Let \(s\to\infty\) along the subsequence with \(V\) and \(j\) fixed, where \(2^{-j}<x\). Then \eqref{eq:energy} becomes
\[
 b\theta^2\int_0^V\E\sum_k\langle z_k,P_vz_k\rangle\,\dd v\ \ge\ (x-2^{-j})\,\theta^2bV-c_0j\log2 .
\]
Set \(\mathcal D(v)=x-\E\sum_k\langle z_k,P_vz_k\rangle\). Since \(P_v\) is a contraction of \(L^2(\R)\) and \(\sum_kz_k^2\le(\sum_kz_k)^2\le1\), we have \(\mathcal D(v)\ge0\). With \(V>\max(2,1/x)\), \(j=\lceil\log_2V\rceil\) and \(C=c_0/(b\theta^2)\) we obtain
\begin{equation}\label{eq:defect}
 \int_0^V\mathcal D(v)\,\dd v\le1+C\log(2V).
\end{equation}

\emph{One cluster at each point.} As \(v\to\infty\), \(P_v\) converges strongly to the identity, so \(\mathcal D(v)\to x-\E\sum_k\|z_k\|_2^2\). By \eqref{eq:defect} this limit is \(0\). Hence almost surely \(\sum_kz_k^2=1\) almost everywhere on \([0,x]\). Since \(z_k\ge0\) and \(\sum_kz_k\le1\), exactly one \(z_k\) equals \(1\) and the others vanish. So \(z_k=\1_{S_k}\) for a partition \((S_k)\) of \([0,x]\), up to null sets.

\emph{Finitely many intervals.} Since \(\1_{S_k}\) takes the values \(0\) and \(1\),
\[
 x-\sum_k\langle\1_{S_k},P_v\1_{S_k}\rangle=\frac v4\iint e^{-v|y-w|}\sum_k|\1_{S_k}(y)-\1_{S_k}(w)|\,\dd y\,\dd w .
\]
The function \(w\mapsto\partial_y\bigl(\frac v2e^{-v|y-w|}\bigr)\) has integral \(0\) and absolute value \(\frac{v^2}2e^{-v|y-w|}\). Hence
\[
 \sum_k\TV(P_v\1_{S_k})\le\frac{v^2}2\iint e^{-v|y-w|}\sum_k|\1_{S_k}(y)-\1_{S_k}(w)|\,\dd y\,\dd w,
\]
which is \(2v\) times the previous quantity. So \(\E\sum_k\TV(P_v\1_{S_k})\le2v\mathcal D(v)\). By \eqref{eq:defect}, \(\liminf_{v\to\infty}v\mathcal D(v)\le C\). Lower semicontinuity of the total variation on \(\R\) and Fatou's lemma give \(\E\sum_k\TV(\1_{S_k})\le2C\). A nonnull \(S_k\) has \(\TV(\1_{S_k})\ge2\). So almost surely only finitely many \(S_k\) are nonnull, and each of them has finite perimeter, which on the line means that it is a finite union of intervals.
\end{proof}

\section{The cost of an interface}\label{sec:interface}

Keep the setting of Section~\ref{sec:structure} and take \(I_s=[1,N_s]\), whose rescaled length is \(1\). From now on \(x\) denotes a position in \((0,1)\). In a subsequential limit as in Proposition~\ref{prop:structure}, call \(x_0\in(0,1)\) an \emph{interface with margin} \(\rho>0\) if there are \(k\ne k'\) such that, up to null sets,
\[
 (x_0-\rho,x_0)\subset S_k\quad\text{and}\quad(x_0,x_0+\rho)\subset S_{k'} .
\]

\begin{proposition}\label{prop:interface}
If \(\beta\theta^2>1\), there is almost surely no interface. Hence \(\nu_1=\theta\,\dd y\) on \([0,1]\) and \(\nu_k=0\) for \(k\ge2\).
\end{proposition}

\begin{proof}
Below we compare \(\E|\mathcal X|\), for a set \(\mathcal X\) of positions near an interface, with a bound at a fixed position integrated over the block. This comparison is that of \cite[Proposition~S4.4]{Bh}. The bound itself is proved differently. Choose \(b<\beta\) with \(b\theta^2>1\). Every interface has some margin. If interfaces occur with positive probability, there is therefore \(\rho>0\) for which the event \(E_\rho\) that some interface has margin \(\rho\) has positive probability. Interfaces with margin \(\rho\) lie in \([\rho,1-\rho]\) and any two of them are at distance at least \(\rho\). On \(E_\rho\) let \(x_0\) be the leftmost one.

The variable \(x_0\) is measurable. Indeed, for rational \(\sigma<\tau\) an interface with margin \(\rho\) exists in \([\sigma,\tau]\) if and only if for every \(n\) there are a rational \(a\) within \(1/n\) of \([\sigma,\tau]\) and \(k\ne k'\) with \((a-\rho+\frac1n,a-\frac1n)\subset S_k\) and \((a+\frac1n,a+\rho-\frac1n)\subset S_{k'}\) up to null sets. One direction is clear and the other follows by compactness, since only finitely many \(S_k\) are nonnull.

Put \(1/U=\rho/2\) and let \(V>2U\). Let \(\mathcal X=\{y:|y-x_0|\le1/V\}\) on \(E_\rho\) and \(\mathcal X=\varnothing\) otherwise. Then \(\mathcal X\subset(0,1)\) and \(\E|\mathcal X|=2\Pp(E_\rho)/V\). We will show that
\begin{equation}\label{eq:cost}
 \Pp(x\in\mathcal X)\le\Bigl(\frac{4U}V\Bigr)^{b\theta^2}\qquad\text{for every }x\in(0,1).
\end{equation}
Integrating over \(x\) then gives \(2\Pp(E_\rho)/V\le(4U/V)^{b\theta^2}\). Since \(U\) is fixed and \(b\theta^2>1\), letting \(V\to\infty\) yields \(\Pp(E_\rho)=0\), a contradiction.

\begin{figure}[t]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,line width=0.6pt,font=\footnotesize]
 \draw[line width=4pt,blue!55!black!45] (0,0)--(5.75,0);
 \draw[line width=4pt,orange!80!black!55] (5.75,0)--(11.5,0);
 \draw (0,-.14)--(0,.14) (11.5,-.14)--(11.5,.14);
 \node[below] at (0,-.15) {\(0\)};
 \node[below] at (11.5,-.15) {\(1\)};
 \draw (5.75,-.2)--(5.75,.2);
 \node[below] at (5.75,-.2) {\(x_0\)};
 \draw[dashed] (6.0,-.95)--(6.0,1.55);
 \node[above] at (6.0,1.55) {\(x\)};
 \draw[|-|] (3.0,.5)--(5.45,.5);
 \draw[|-|] (6.55,.5)--(9.0,.5);
 \node at (4.2,.8) {\(W_L\)};
 \node at (7.85,.8) {\(W_R\)};
 \draw[<->] (6.0,-.6)--(6.55,-.6);
 \node[below] at (6.4,-.6) {\(1/V\)};
 \draw[<->] (6.0,1.3)--(9.0,1.3);
 \node[above] at (7.5,1.3) {\(1/U\)};
 \node at (1.4,.45) {\(S_k\)};
 \node at (10.3,.45) {\(S_{k'}\)};
\end{tikzpicture}
\caption{An interface \(x_0\) within \(1/V\) of \(x\), in rescaled position. The clusters that fill \(W_L\) and \(W_R\) at density \(\theta\) belong to different clusters of the block, so all edges between them are closed. This has probability about \(\exp\bigl(-b\theta^2\iint_{W_L\times W_R}(w-y)^{-2}\bigr)\), a power of \(U/V\).}
\label{fig:interface}
\end{figure}

\emph{Setup for \eqref{eq:cost}} (Figure~\ref{fig:interface}). The left side vanishes unless \(x\in(1/U,1-1/U)\). Fix such an \(x\) and let
\[
 W_L=\Bigl[x-\frac1U,x-\frac1V\Bigr],\qquad W_R=\Bigl[x+\frac1V,x+\frac1U\Bigr].
\]
If \(x\in\mathcal X\), then \(|x-x_0|\le1/V<\rho/4\), so \(W_L\subset[x_0-\rho,x_0]\) and \(W_R\subset[x_0,x_0+\rho]\). Split \([1,N_s]\) into the left part \([1,\lfloor xN_s\rfloor]\) and the right part \((\lfloor xN_s\rfloor,N_s]\). For \(\eta>0\) let \(\mathcal A\) be the union of the internal clusters of the left part that have at least \(\eta N_s\) points in \(W_L\), and let \(\mathcal B\) be the union of the internal clusters of the right part that have at least \(\eta N_s\) points in \(W_R\). Here and below, sites are identified with their rescaled positions. Let
\[
 \mathcal G_s=\{\text{no open edge joins }\mathcal A\cap W_L\text{ to }\mathcal B\cap W_R\}.
\]

\emph{Step 1: \(\Pp(x\in\mathcal X)\le\liminf_s\Pp(\mathcal G_s)\).} Let \(\mathcal F_s\) be the event that at most one internal cluster of \([1,N_s]\) has at least \(\eta N_s\) points in \(W_L\), at most one has at least \(\eta N_s\) points in \(W_R\), and none has both properties. Then \(\mathcal F_s\subset\mathcal G_s\). Indeed, every cluster in \(\mathcal A\) lies in a cluster of the block with at least \(\eta N_s\) points in \(W_L\), so \(\mathcal A\) lies in a single cluster of the block. Likewise \(\mathcal B\) lies in a single cluster of the block. These two are different, so no open edge joins \(\mathcal A\) to \(\mathcal B\).

By Skorokhod's theorem we may assume that the profiles of \([1,N_s]\) converge almost surely along the subsequence. If \(x\in\mathcal X\), then in the limit only one cluster \(C_k\) charges \(W_L\), only one cluster \(C_{k'}\) charges \(W_R\), and \(k\ne k'\). Only the ranks up to \(1/\eta\) can have \(\eta N_s\) points, and the limits have no atoms, so the masses of these finitely many clusters in \(W_L\) and \(W_R\) converge. Hence \(\mathcal F_s\) occurs for all large \(s\) in the subsequence. Fatou's lemma gives \(\Pp(x\in\mathcal X)\le\liminf_s\Pp(\mathcal F_s)\le\liminf_s\Pp(\mathcal G_s)\).

\emph{Step 2: a bound on \(\Pp(\mathcal G_s)\).} The left part, the right part and the edges between them are independent. So, given both parts,
\[
 \Pp(\mathcal G_s\mid\text{left, right})=\exp\Bigl(-\sum_{u\in\mathcal A\cap W_L,\ w\in\mathcal B\cap W_R}K_{w-u}\Bigr).
\]
All distances here are at least \(2N_s/V-1\), so \(K_{w-u}\ge b/(w-u)^2\) for large \(s\). Pass to a further subsequence, chosen independently of \(\eta\), along which the profiles of the left and right parts also converge in law. Proposition~\ref{prop:structure} applies to both parts, because it holds for intervals of length asymptotic to \(xN_s\) and to \((1-x)N_s\) with the same scales \(N_s\). In the limit the clusters of the left part fill sets \(S^L_i\) that partition \([0,x]\), at density \(\theta\), and those of the right part fill sets \(S^R_i\) that partition \([x,1]\). Let \(f^L_\eta\) be the indicator of the union of the \(S^L_i\) with \(\theta|S^L_i\cap W_L|>\eta\), and define \(f^R_\eta\) in the same way with \(W_R\). By Fatou's lemma,
\[
 \limsup_s\Pp(\mathcal G_s)\le\E\exp\Bigl(-b\theta^2\iint_{W_L\times W_R}\frac{f^L_\eta(y)f^R_\eta(w)}{(w-y)^2}\,\dd y\,\dd w\Bigr),
\]
with the upper limit taken along the further subsequence. As \(\eta\to0\), \(f^L_\eta\uparrow1\) almost everywhere on \(W_L\) and \(f^R_\eta\uparrow1\) almost everywhere on \(W_R\). With Step 1,
\[
 \Pp(x\in\mathcal X)\le\exp\Bigl(-b\theta^2\iint_{W_L\times W_R}\frac{\dd y\,\dd w}{(w-y)^2}\Bigr).
\]
The integral equals
\[
 \int_{1/V}^{1/U}\!\!\int_{1/V}^{1/U}\frac{\dd y\,\dd w}{(y+w)^2}=\log\frac{(1/U+1/V)^2}{4/(UV)}\ge\log\frac V{4U},
\]
which proves \eqref{eq:cost}.

\emph{Conclusion.} The \(S_k\) are finite unions of intervals that partition \([0,1]\). Without interfaces one of them is all of \([0,1]\) up to a null set. It carries the largest mass, so \(k=1\).
\end{proof}

Every subsequential limit is thus the same, and the whole sequence converges.

\begin{corollary}\label{cor:block}
Suppose \(\beta\theta^2>1\). For every finite family of intervals \(A\subset[0,1]\) of positive length, the density of the largest internal cluster of \([1,N_s]\) in \(N_sA\) tends to \(\theta\) in probability as \(s\to\infty\), for all \(A\) in the family simultaneously.
\end{corollary}

\section{Proof of the theorem}\label{sec:conclusion}

We use a sufficient condition for percolation in a model with both sites and bonds. The definition of good blocks and the facing layers \(E_j,E_j^*\) below are taken from \cite[Section~S5]{Bh}.

\begin{proposition}\label{prop:site}
For every \(a>1\) there are \(p_*<1\) and \(D_*<\infty\) with the following property. Let the sites of \(\Z\) be present independently with probability at least \(p_*\). Given the present sites, let the pairs \(\{i,j\}\) of present sites be open independently, with probability at least \(1-\exp(-a/(|i-j|+1)^2)\) if \(|i-j|\ge2\) and at least \(1-e^{-D_*}\) if \(|i-j|=1\). Then there is an infinite cluster with positive probability.
\end{proposition}

Results of this kind are due to Newman and Schulman \cite{NS}, who also consider site-bond percolation, and to Imbrie and Newman \cite{IN}. A hierarchical version is \cite[Theorem~1.5]{BH}. We need the form above. The renormalization proof of Duminil-Copin, Garban and Tassion \cite[Lemma~2]{DGT} carries over, and Appendix~\ref{app:site} gives the details.

\begin{proof}[Proof of Proposition~\ref{prop:upper}]
Suppose \(\lambda_cB\,\theta_c^2>1\) with \(\theta_c=\theta(\lambda_c)\), so that \(\theta_c>0\). Choose \(a>1\), \(B'<B\) and \(0<\theta'<\theta_c\) with \(\lambda_cB'\theta'^2>a\). Take \(p_*\) and \(D_*\) from Proposition~\ref{prop:site}, let \(n_0\) be such that \(J_d\ge B'/d^2\) for \(d\ge n_0\), and fix an integer \(q\ge16D_*/a\).

\emph{Good blocks.} For \(L=2^k\) with \(L\ge2^qn_0\) and \(0\le j<q\) put \(\ell_j=2^{-j}L\),
\[
 E_j=(\ell_j/2,\ell_j]\cap\Z,\qquad E_j^*=\{L+1-i:i\in E_j\}.
\]
Call \([1,L]\) \emph{good} if it has an internal cluster \(C\) with \(|C|\ge\theta'L\) and with \(|C\cap E_j|\ge\theta'\ell_j/2\) and \(|C\cap E_j^*|\ge\theta'\ell_j/2\) for all \(0\le j<q\). Corollary~\ref{cor:block} at \(\lambda=\lambda_c\) gives \(\Pp_{\lambda_c}([1,N_s]\text{ is good})\to1\). Fix \(L=N_s\ge2^qn_0\) for which this probability exceeds \(p_*\). The event depends on finitely many pairs, so its probability is continuous in \(\lambda\). Hence there is \(\lambda<\lambda_c\) with
\[
 \Pp_\lambda([1,L]\text{ is good})>p_*\qquad\text{and}\qquad\lambda B'\theta'^2>a .
\]

\emph{Percolation at this \(\lambda\).} Partition \(\Z\) into translates \((I_i)_{i\in\Z}\) of \([1,L]\), and in each good block choose a cluster \(C_i\) as in the definition by a fixed rule. Blocks are good independently of each other. Given the configurations inside the blocks, \(C_i\) and \(C_j\) are joined by an open edge independently for different pairs of good blocks, with probability \(1-\exp\bigl(-\lambda\sum_{x\in C_i,\,y\in C_j}J_{|x-y|}\bigr)\).

If \(|i-j|=d\ge2\), all distances \(|x-y|\) lie in \([n_0,(d+1)L]\). The exponent is at least
\[
 \frac{\lambda B'(\theta'L)^2}{((d+1)L)^2}\ge\frac a{(d+1)^2}.
\]

If \(j=i+1\), consider for \(0\le m<q\) the copies of \(E_m^*\) in \(I_i\) and of \(E_m\) in \(I_{i+1}\). The \(q\) sets of pairs so obtained are disjoint. Distances between the two copies lie in \([\ell_m,2\ell_m]\) and are at least \(n_0\). So each \(m\) contributes at least \(\lambda B'(\theta'\ell_m/2)^2/(2\ell_m)^2\ge a/16\) to the exponent, which is therefore at least \(qa/16\ge D_*\).

The lower bounds \(1-e^{-a/(d+1)^2}\) and \(1-e^{-D_*}\) do not depend on the configurations inside the good blocks. Given these configurations the bonds between good blocks are independent. So the block process dominates the process of Proposition~\ref{prop:site} in which the present sites are the good blocks and the bonds have exactly these probabilities. By that proposition there is an infinite cluster of blocks with positive probability, hence an infinite cluster in \(\Z\) at \(\lambda<\lambda_c\). This contradicts the definition of \(\lambda_c\).
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
For \(\lambda>\lambda_c\), \eqref{eq:lower} gives \(\lambda B\,\theta(\lambda)^2\ge1\). It remains to see that \(\theta\) is right-continuous. Let \(\lambda<\lambda'\) and obtain \(G_{\lambda'J}\) from \(G_{\lambda J}\) by adding independent edges. If the cluster of \(0\) has fewer than \(n\) points at \(\lambda\) and at least \(n\) at \(\lambda'\), then an added edge touches the former cluster. So
\[
 0\le\Pp_{\lambda'}(|\cl_0|\ge n)-\Pp_\lambda(|\cl_0|\ge n)\le2n(\lambda'-\lambda)\sum_dJ_d .
\]
Thus \(\theta\) is the decreasing limit as \(n\to\infty\) of continuous nondecreasing functions, and is right-continuous. Hence \(\lambda_cB\,\theta(\lambda_c)^2\ge1\), and Proposition~\ref{prop:upper} gives equality.
\end{proof}

\section{Remarks}\label{sec:remarks}

\begin{remark}[The threshold is positive and finite]\label{rem:finite}
If \(2\lambda\sum_dJ_d<1\), exploring the cluster of \(0\) is dominated by a subcritical branching process and \(\theta(\lambda)=0\). For large \(\lambda\) percolation was proved in \cite{NS}. It also follows from Proposition~\ref{prop:site} with \(a=2\). Let \(J_d\ge B'/d^2>0\) for \(d\ge n_0\) and take \(L=2n_0+1\). The pairs in \([1,L]\) at distance at least \(n_0\) connect all of \([1,L]\), since each point is at such a distance from \(1\) or from \(L\), and so are \(1\) and \(L\) from each other. So the probability that \([1,L]\) is connected tends to \(1\) as \(\lambda\to\infty\). Between two connected blocks with indices at distance \(d\ge2\) the exponent is at least \(\lambda B'/(d+1)^2\), and between neighboring blocks it is at least \(\lambda J_L>0\). So the proposition applies for large \(\lambda\).
\end{remark}

\begin{remark}[Kernels without a limit]\label{rem:liminf}
Let \(B_-=\liminf n^2J_n\) and \(B_+=\limsup n^2J_n\), with \(0<B_-\le B_+<\infty\). The proofs give
\[
 \lambda_cB_-\,\theta(\lambda_c)^2\le1\le\lambda_cB_+\,\theta(\lambda_c)^2 .
\]
The boundary cost \eqref{eq:log} holds with \(\beta=\lambda B_+\), and one takes \(c_0>\lambda B_+\) in \eqref{eq:record}. Lower bounds on the couplings enter only through \(b\) and \(B'\), which are now taken below \(\lambda B_-\) and \(B_-\). The second inequality follows from Lemma~\ref{lem:lower} for \(\lambda>\lambda_c\) and right-continuity, as in the proof of Theorem~\ref{thm:main}.
\end{remark}

\begin{remark}[Where independence is used]
The removed edges in Lemma~\ref{lem:response} are independent of the remaining graph, and so are the edges across the cut in Proposition~\ref{prop:interface}. For random-cluster measures with \(q>1\) neither holds. We do not know how to adapt the argument to them. The case \(q=2\) corresponds to the Ising chains treated in \cite{Bh}.
\end{remark}

\appendix

\section{The lower bound for general kernels}\label{app:lower}

We prove \eqref{eq:lower} in the following form. The result is due to Aizenman and Newman \cite{AN} and Newman and Schulman \cite{NS}. The proof follows Duminil-Copin, Garban and Tassion \cite[Theorem~1(ii) and Lemma~3]{DGT}, who write it for \(J_n=1/n^2\) with an arbitrary nearest-neighbor coupling.

\begin{lemma}\label{lem:lower}
Let \(K\) be a kernel with \(\limsup_dd^2K_d\le\beta<\infty\). If \(\theta=\theta_K>0\), then \(\beta\theta^2\ge1\).
\end{lemma}

\begin{proof}
Suppose \(\theta>0\) and \(\beta\theta^2<1\). Note that \(\theta\le1-\exp(-2\sum_dK_d)<1\). Fix \(\beta'>\beta\), \(\theta<\rho\le1\) and \(\varepsilon>0\) with \(\kappa:=(1+\varepsilon)\beta'\rho^2<1\), and \(d_0\) with \(K_d\le\beta'/d^2\) for \(d\ge d_0\). For \(n\ge1\) and \(i\in\Z\) put \(B_i(n)=[3n(i-1),3n(i+1))\). Call \(B_i(n)\) \emph{\(n\)-crossed} if some \(x<3n(i-1)\) and \(y\ge3n(i+1)\) are joined by a path of open edges of length at most \(n\).

An edge of length at most \(n\) cannot jump over the block. Take the first visit of the path to the right side of the block and the last visit to the left side before it. Between them the path stays in the block. So being \(n\)-crossed is an event of the edges of length at most \(n\) with at least one endpoint in \(B_i(n)\). Let \(p(n)\) be the probability that \(B_0(n)\) is not \(n\)-crossed. It depends on finitely many edges, so \(p(n)>0\).

\paragraph{Step 1.} \emph{There are \(n_0\) and \(C_0\) such that \(p(Cn)\ge\min\{p(n),1/C\}\) for all \(n\ge n_0\) and all integers \(C\ge C_0\).}

The probability that \(0\) is joined to a point at distance greater than \(R\) tends to \(\theta\) as \(R\to\infty\). Fix \(R\) for which it is less than some \(\rho_1\in(\theta,\rho)\). Delete all edges longer than \(Cn\). Call an edge short if its length is at most \(n\) and long if it is in \((n,Cn]\). A long open edge \(\{x,y\}\) is a \emph{bridge} if, in the configuration without \(\{x,y\}\), \(x\) is joined to a point at distance greater than \(R\) from \(x\) and \(y\) to a point at distance greater than \(R\) from \(y\). Call \(B_i(n)\) \emph{bridged} if
\begin{enumerate}
\item[(1)] some bridge \(\{x,y\}\) has \(x<3n(i-1)\) and \(y\ge3n(i+1)\), or
\item[(2)] some long open edge has an endpoint in \([3ni-5n,3ni+5n)\).
\end{enumerate}
Let \(\mathcal U\) be the set of unbridged blocks \(B_i(n)\subset[-Cn,Cn)\) with \(i\) divisible by \(3\). Take \(n\ge n_0\), where \(n_0\) depends on \(K,\beta',\rho,\rho_1,\varepsilon\) and \(R\) but not on \(C\), with \(n_0>2R\) and \(n_0-2R\ge d_0\), and large enough for (c) below.

(a) \emph{If \(B_0(Cn)\) is \(Cn\)-crossed, every block in \(\mathcal U\) is \(n\)-crossed.} Take a simple open path with edges of length at most \(Cn\) from \(x'<-3Cn\) to \(y'\ge3Cn\), and let \(B_i(n)\in\mathcal U\). Suppose the path has an edge \(\{x,y\}\) with \(x<3n(i-1)\) and \(y\ge3n(i+1)\). Its length is at least \(6n\), so it is long. Since \(B_i(n)\subset[-Cn,Cn)\), we have \(x\ge y-Cn\ge-2Cn\) and \(y\le2Cn\). The rest of the path joins \(x\) and \(y\), without using \(\{x,y\}\), to \(x'\) and \(y'\) in some order, and \(|x-x'|,|x-y'|,|y-x'|,|y-y'|\) are all at least \(Cn>R\). So \(\{x,y\}\) is a bridge, which contradicts (1). Hence no edge of the path jumps over the block, and the path contains a passage from the left of the block to its right whose intermediate points are in the block. All edges of this passage have an endpoint in the block, so by (2) they are short, and the block is \(n\)-crossed.

(b) \emph{Conditional independence.} Let \(\mathcal H\) be generated by the state of all long edges and of all short edges with an endpoint within distance \(R\) of an endpoint of an open long edge. Then \(\mathcal U\) is \(\mathcal H\)-measurable. If \(B_i(n)\in\mathcal U\), every endpoint \(z\) of an open long edge satisfies \(|z-3ni|\ge5n\). A revealed short edge has both endpoints within \(R+n<2n\) of such a \(z\), so none of its endpoints lies in \(B_i(n)=[3ni-3n,3ni+3n)\). So, given \(\mathcal H\), the short edges touching \(B_i(n)\) keep their original law. Two blocks with different indices divisible by \(3\) are at distance greater than \(n\), so no short edge touches both. Therefore, given \(\mathcal H\), the blocks of \(\mathcal U\) are \(n\)-crossed independently with probability \(1-p(n)\) each. With \(t=\min\{p(n),1/C\}\), (a) gives
\[
 1-p(Cn)\le\E(1-p(n))^{|\mathcal U|}\le\E(1-t)^{|\mathcal U|}\le1-(1-e^{-1})\,t\,\E|\mathcal U| .
\]
In the last step we used \(|\mathcal U|\le C\), hence \(t|\mathcal U|\le1\), and \(e^{-u}\le1-(1-e^{-1})u\) on \([0,1]\).

(c) \emph{\(\E|\mathcal U|\ge cC^{1-\kappa}\) with \(c>0\) independent of \(n\) and \(C\).} The events ``\(\{x,y\}\) is not a bridge'' and ``\(\{x,y\}\) is closed'' are decreasing. By Harris' inequality the probability that \(B_i(n)\) is unbridged is at least the product of their probabilities over the pairs in (1) and (2). For a pair of length \(d>n\), let \(S\) be the set of other pairs with one endpoint within \(R\) of \(x\) and the other within \(R\) of \(y\). If all pairs in \(S\) are closed, the two connection events in the definition of a bridge are determined by disjoint sets of edges, and each has probability at most \(\rho_1\). So for \(n\ge n_0\)
\[
 \Pp(\{x,y\}\text{ is a bridge})\le K_d\Bigl[\rho_1^2+(2R+1)^2\frac{\beta'}{(n-2R)^2}\Bigr]\le\rho^2K_d .
\]
Since \(\rho^2K_d\le\beta'/n^2\) is small, \(1-u\ge e^{-(1+\varepsilon)u}\) for these values. There are \(d-6n\) pairs of length \(d\) in (1), so for \(C\ge6\) the product over (1) is at least
\[
 \exp\Bigl(-(1+\varepsilon)\rho^2\beta'\sum_{d=6n}^{Cn}\frac{d-6n}{d^2}\Bigr)\ge\exp\Bigl(-\kappa\sum_{d=6n}^{Cn}\frac1d\Bigr)\ge C^{-\kappa},
\]
because \(\sum_{d=6n}^{Cn}1/d\le1/(6n)+\log(C/6)\le\log C\). The product over (2) is at least \(\exp(-10n\cdot2\sum_{d>n}\beta'/d^2)\ge e^{-20\beta'}\). The number of admissible \(i\) is at least \(C/9\) for large \(C\). This proves (c).

So \(p(Cn)\ge(1-e^{-1})\,c\,C^{1-\kappa}\,t\ge t\) once \(C\ge C_0\).

\paragraph{Step 2.} Take \(n_0\) as in Step 1 and an integer \(C\ge C_0\) with \(p(n_0)\ge1/C\). By induction \(p(n)\ge1/C\) for all \(n=C^kn_0\), \(k\ge0\). For such \(n\) let \(\mathcal A_n\) be the event that some point of \([-3n,3n)\) is joined to a point outside \([-9n,9n)\), and \(\mathcal B_n\) the event that all edges longer than \(n\) with an endpoint in \([-9n,9n)\) are closed. Then \(\Pp(\mathcal B_n)\ge\exp(-18n\cdot2\sum_{d>n}\beta'/d^2)\ge e^{-36\beta'}\). Suppose \(\mathcal B_n\) occurs and neither \(B_{-2}(n)=[-9n,-3n)\) nor \(B_2(n)=[3n,9n)\) is \(n\)-crossed. Then \(\mathcal A_n\) does not occur, since a path from \([-3n,3n)\) to the outside of \([-9n,9n)\), stopped at its first exit, uses only edges of length at most \(n\) and must pass over one of these two blocks. The three events are decreasing, so by Harris' inequality \(\Pp(\mathcal A_n)\le1-e^{-36\beta'}C^{-2}\) for all \(n=C^kn_0\).

But \(\mathcal A_n\) contains the event that some point of \([-3n,3n)\) lies in an infinite cluster. Its probability tends to \(1\) as \(n\to\infty\), because \(\theta>0\) and by ergodicity an infinite cluster exists almost surely. This is a contradiction.
\end{proof}

\section{Proof of the site-bond criterion}\label{app:site}

\begin{proof}[Proof of Proposition~\ref{prop:site}]
By monotonicity we may assume equality in all the probabilities. Fix \(a'\in(1,a)\) and \(\vartheta\in(3/4,1)\) with \(a'\vartheta^2>1\), and \(d_0\) with \(a/(d+1)^2\ge a'/d^2\) for \(d\ge d_0\). For integers \(K\ge1\) and \(i\) let \(B^i_K=[K(i-1),K(i+1))\). For \(\tau<1\) call \(B^i_K\) \emph{\(\tau\)-good} if the graph induced on its present sites has a cluster with at least \(2\tau K\) points, and \emph{\(\tau\)-bad} otherwise. Let \(u(K,\tau)\) be the probability that it is bad.

\paragraph{Step 1.} \emph{There is \(C_0\) such that for all integers \(K\ge d_0\) and \(C\ge C_0\) and all \(\tau\in[\vartheta,1)\)}
\begin{equation}\label{eq:renorm}
 u(CK,\tau-C_0/C)\le\tfrac1{100}u(K,\tau)+2C^2u(K,\tau)^2 .
\end{equation}

Consider the blocks \(B^j_K\subset B^0_{CK}\), that is \(|j|\le C-1\). Recall that \(\tau\ge\vartheta>3/4\). A \(\tau\)-good block of length \(2K\) has a unique cluster with at least \(2\tau K\) points. We call it the large cluster. For two consecutive good blocks these clusters intersect, since each misses fewer than \(K/2\) of the \(K\) common sites.

If two disjoint blocks \(B^j_K\) are bad, we use that they are independent and that there are at most \(2C^2\) such pairs. This gives the last term of \eqref{eq:renorm}. If no block is bad, all large clusters are connected. They contain at least \(2\tau K\) points in each of the \(C\) disjoint blocks with \(j=-C+1,-C+3,\dots,C-1\), so \(B^0_{CK}\) is \(\tau\)-good. In the remaining case let \(i\) be the smallest index of a bad block. All bad blocks are among \(B^i_K\) and \(B^{i+1}_K\). The large clusters of the blocks with \(j\le i-2\) form a connected set \(\mathcal L\subset[-CK,K(i-1))\), and those of the blocks with \(j\ge i+2\) a connected set \(\mathcal R\subset[K(i+1),CK)\). Counting disjoint blocks,
\[
 |\mathcal L|\ge\tau K(C+i-2),\qquad|\mathcal R|\ge\tau K(C-i-2).
\]

\emph{Case \(|i|>C-C_0/4\).} One of the two sets has at least \(\tau K(2C-C_0/4-2)\ge2(\tau-C_0/C)CK\) points if \(C_0\ge2\). So \(B^0_{CK}\) is \((\tau-C_0/C)\)-good.

\emph{Case \(|i|\le C-C_0/4\).} Here \(|\mathcal L|+|\mathcal R|\ge2\tau K(C-2)\ge2(\tau-C_0/C)CK\) if \(C_0\ge2\). So \(B^0_{CK}\) can be \((\tau-C_0/C)\)-bad only if no open edge joins \(\mathcal L\) to \(\mathcal R\). Both sets are determined by the configuration inside \(K\)-blocks. The pairs between them have length more than \(2K\), so they lie in no \(K\)-block and are independent of \(\mathcal L\) and \(\mathcal R\). For integers \(1\le n\le(C-i-1)/2\), goodness of the blocks \(i+2,i+4,\dots,i+2n\) gives
\[
 \bigl|\mathcal R\cap[K(i+1),K(i+1)+2Kn)\bigr|\ge2\tau Kn .
\]
So the \(m\)-th point of \(\mathcal R\) to the right of \(Ki\), when \(m\) is at most the number of points guaranteed in this way, is at distance at most \(3K+m/\tau\) from \(Ki\). The same holds for \(\mathcal L\) on the left. If \(C_0\) is large, both sets have at least \(R:=\lfloor K(C-|i|)/4\rfloor\) points of this kind. The probability that no open edge joins \(\mathcal L\) to \(\mathcal R\) is therefore at most
\[
 \exp\Bigl(-a'\sum_{m,n=1}^R\Bigl(6K+\frac{m+n}\tau\Bigr)^{-2}\Bigr)\le\exp\Bigl(-a'\tau^2\sum_{m,n=1}^R(6K+m+n)^{-2}\Bigr)\le\Bigl(\frac c{C-|i|}\Bigr)^{a'\vartheta^2}
\]
with an absolute constant \(c\). The event that \(B^i_K\) is bad is independent of the configuration in the blocks \(j\notin\{i-1,i,i+1\}\) and of the pairs between \(\mathcal L\) and \(\mathcal R\). So this case contributes at most
\[
 u(K,\tau)\sum_{|i|\le C-C_0/4}\Bigl(\frac c{C-|i|}\Bigr)^{a'\vartheta^2}\le\tfrac1{100}u(K,\tau)
\]
for \(C_0\) large, because \(a'\vartheta^2>1\). This proves \eqref{eq:renorm}.

\paragraph{Step 2.} Let \(C_n=n^3C_1\) with an integer \(C_1\ge\max(C_0,d_0)\), let \(K_1=C_1\) and \(K_{n+1}=C_{n+1}K_n\), and let \(\tau_{n+1}=\tau_n-C_0/C_{n+1}\) with \(\tau_1\in(\vartheta,1)\). Take \(C_1\) so large that \(\tau_n\ge\vartheta\) for all \(n\). Choose \(p_*\) and \(D_*\) with
\[
 2C_1(1-p_*)+2C_1e^{-D_*}\le10^{-5}C_1^{-2}.
\]
A block with all its sites present and all its nearest-neighbor pairs open is good, so \(u(K_1,\tau_1)\le10^{-5}C_1^{-2}\). Let \(w_n=C_n^2\,u(K_n,\tau_n)\). Since \(C_{n+1}\le8C_n\), Step 1 gives
\[
 w_{n+1}\le\tfrac{64}{100}w_n+2\cdot8^4w_n^2,
\]
and \(w_n\le10^{-5}\) for all \(n\) by induction. So \(B^0_{K_n}\) is \(\vartheta\)-good with probability at least \(1/2\). By translation invariance \(0\) lies in a cluster with at least \(2\vartheta K_n\ge\frac32K_n\) points with probability at least \(\vartheta/2\ge\frac38\). This holds for every \(n\), so \(0\) lies in an infinite cluster with probability at least \(\frac38\).
\end{proof}

\end{document}